%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\kiwirunningheads

\kiwititle{An integral test for favourite sites}{The Brownian favourite location and an integral test for favourite sites of simple random walk}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
The probability that the favourite location of standard Brownian motion at time one exceeds \(x\) is of order \(x^{-3}e^{-x^2/2}\). For simple symmetric random walk and a positive nondecreasing sequence \(a_n\), we prove that the series \(\sum_n e^{-a_n^2/2}/(n a_n)\) determines whether the favourite sites cross \(\sqrt n\,a_n\) infinitely often. Convergence eventually puts every favourite strictly below the boundary. Divergence puts all favourites strictly above it at infinitely many common times. These results prove two conjectures of Shi and Tóth and answer a question of Erdős and Révész and of Bass and Griffin. The proof uses a stopped change of drift, a two-point local-time estimate and a second moment argument on a logarithmic time grid.
\end{abstract}
\maketitle

\input{argument}
\input{references}

\end{document}

%% file: argument.tex
\section{Introduction}

A simple symmetric random walk can reach a distant site by moving steadily in one direction. For the site to become a favourite, the walk must also visit it at least as often as any site it left behind. How much does that second requirement cost?

Let \(S\) start at zero on \(\mathbb Z\), let \(\xi(n,z)\) count its visits to \(z\) at times \(0,\ldots,n\), and set
\[
 F_n=\{z:\xi(n,z)=\max_{u\in\mathbb Z}\xi(n,u)\}.
\]
Erdős and Révész~\cite{ER} and Bass and Griffin~\cite{BG} asked for an upper-function test for these sites, as recalled by Shi and Tóth~\cite[\S2.2]{ST}. The walk and a favourite site have the same iterated-logarithm constant one on the scale \(\sqrt{2n\log\log n}\)~\cite[Theorems B and D]{ST}, see also~\cite{CRS}. The classical upper-function test for the walk uses the series \(\sum_n a_n e^{-a_n^2/2}/n\)~\cite[(2.2)]{ST}. A separating boundary was already known from work of Erdős and Révész~\cite[Theorem C]{ST}. It is crossed infinitely often by the walk and eventually avoided by its favourite site. Csáki and Shi~\cite{CS} studied the gap between the running maximum and the favourite site. For the lower escape rate see Bass and Griffin~\cite{BG} and Bass~\cite{Bass}. Here we determine which nondecreasing thresholds on the diffusive scale the favourite sites themselves cross infinitely often.

\begin{theorem}[Integral test]\label{walk}
Let \(a_n>0\) be deterministic and nondecreasing, and put
\[
 I(a)=\sum_{n\ge1}\frac{e^{-a_n^2/2}}{n a_n}.
\]
Almost surely the following alternatives hold.
\begin{itemize}
\item If \(I(a)<\infty\), then \(\max F_n<\sqrt n\,a_n\) for all sufficiently large \(n\).
\item If \(I(a)=\infty\), then \(\min F_n>\sqrt n\,a_n\) for infinitely many \(n\).
\end{itemize}
\end{theorem}

There is no choice of tie-breaking in the statement. For example, take \(a_n^2=2\log\log n+\gamma\log\log\log n\) for large \(n\). With \(u=\log\log n\), the integral for the series is comparable at infinity to \(\int u^{-(1+\gamma)/2}\,du\). Thus the second alternative holds precisely when \(\gamma\le1\), whereas the walk crosses infinitely often for \(\gamma\le3\).

The power of \(a_n\) in the test comes from a fixed-time Brownian question. Let \(B\) be a standard one-dimensional Brownian motion from zero and \(L_s(y)\) its jointly continuous local times, normalized by
\[
 \int_0^s f(B_u)\,du=\int_{\mathbb R} f(y)L_s(y)\,dy .
\]
Let \(U\) be any measurable maximizer of \(L_1\). It is almost surely unique at this fixed time~\cite[\S2.2]{ST}, though our proof does not use uniqueness.

\begin{theorem}[Brownian tail]\label{tail}
There are absolute constants \(0<c<C\) such that, for all sufficiently large \(x\),
\[
 c x^{-3}e^{-x^2/2}\ \le\ \mathbb P(U>x)\ \le\ C x^{-3}e^{-x^2/2}.
 \tag{1}
\]
\end{theorem}

As recalled by Shi and Tóth~\cite[\S3.5]{ST}, Borodin~\cite{Bor} expressed a double Laplace transform for the law of \(|U|\) in terms of Whittaker functions. Shi and Tóth report that they could not extract the tail from that formula.

Together the two theorems answer Question 2.2 and prove Conjectures 2.3 and 2.4 in Shi and Tóth~\cite{ST}, with exponent \(\nu=3\). The estimate determines the power without identifying a limiting multiplicative constant. Bertoin and Marsalle~\cite{BM} used a related connection with radial Ornstein--Uhlenbeck processes to study favourite points of Brownian motion with positive drift. Here we introduce drift only until first passage to a distant level.

\subsection{How the powers arise}
Rescale so that a Brownian path has time \(t=x^2\) to produce a favourite beyond \(t\). Giving the path unit drift up to its first hit of \(t\) extracts the Gaussian factor \(e^{-t/2}\). The hitting density near \(t\) costs \(t^{-1/2}\). The remaining path must make a local-time peak that beats the maximum accumulated on a spatial interval of length comparable to \(t\). We show that this costs another factor of order \(1/t\). For the lower bound we divide the crossing into three pieces, leaving a duration with a bounded density available even while excluding high local times.

The walk test uses about \(a^2\) trials per unit of logarithmic time at threshold \(a\). Multiplying \(a^2\) by the Brownian factor \(a^{-3}\) gives the power \(a^{-1}\) in \(I(a)\). To justify that count we need control throughout a short interval for convergence, and a local-time gap together with bounds on the endpoint and running maximum for divergence.

\subsection{Related preprint}
The Brownian proof and integral test were pushed to the author's GitHub repository on 18 December 2026~\cite{Tail,First}. Wang's preprint of 30 December~\cite[Theorems 1.1 and 1.2]{Wang} proves both results with the same treatment of ties. It also proves integral tests for Brownian favourites at integer and continuous times and gives conditional bounds on maximum local time and overshoot given a distant favourite~\cite[Corollary 4.2]{Wang}. The proofs share the stopped change of drift, tilted Ray--Knight profiles, division of the crossing into thirds and a maximal estimate for near-favourites. Both use a lower event controlling the endpoint and local-time gap, a second moment on a logarithmic grid, removal of an initial segment and Révész's coupling. For the high peak after the crossing, Wang samples a grid in \([2,3]\). Here we integrate the measure of high sites in \([1,2]\) and use the law of the sum of local times at two points.

\section{Spatial local times under drift and exponential killing}
\label{profiles}

We give the estimates used for Theorem~\ref{tail}. Let \(Z^{(d)}\) denote the nonnegative spatial diffusion with generator
\[
 \mathcal G_d=2z\,\partial_z^2+(d-2z)\,\partial_z,\qquad d=0\text{ or }2,
\]
with \(Z^{(0)}\) absorbed at zero. Write \(\mathbb P_+\) for Brownian motion with drift \(+1\) and \(\mathbb P_0\) for ordinary Brownian motion. A Brownian hitting time of a positive level \(a\) is \(\tau_a\). Under \(\mathbb P_+\), the field \(L_{\tau_a}(a-s)\), \(s\ge0\), is \(Z^{(2)}\) from zero for \(0\le s\le a\) and then \(Z^{(0)}\) from its terminal value. There is no local time to the right of \(a\).

We derive the tilted law from the Ray--Knight theorems~\cite[Chapter XI]{RY}. The first Ray–Knight theorem under \(\mathbb P_0\) gives this same description with ordinary squared Bessel generators \(2z\partial_z^2+d\partial_z\), without the drift term \(-2z\partial_z\). The weight for changing to \(\mathbb P_+\) at \(\tau_a\) is \(e^{a-\tau_a/2}\), and \(\tau_a=\int_0^\infty L_{\tau_a}(a-s)\,ds\). For a \(\operatorname{BESQ}(d)\) spatial segment the function \(h(z)=e^{-z/2}\) obeys
\[
 (2z\partial_z^2+d\partial_z-z/2)h=-(d/2)h.
\]
The finite-time Feynman–Kac change by \(h\) has generator \(\mathcal G_d\): Itô's formula gives the martingale
\(e^{ds/2-(1/2)\int_0^s Z_r\,dr}h(Z_s)/h(Z_0)\), bounded above on each bounded time interval. On an infinite \(\operatorname{BESQ}(0)\) branch the terminal weighting is just \(e^{-(1/2)\int_0^\infty Z_r\,dr}\), of expectation \(h(Z_0)\), by absorption at zero and dominated convergence in the martingale formula. Integrating that terminal branch therefore gives the required \(h\) terminal weight for the finite dimension-two segment, with factor \(e^{-a}\). These facts prove the claimed transformed description. The time-\(\tau_a\) Girsanov formula follows first on \(\{\tau_a\le s\}\) by finite-time change of measure and stopping, then by \(s\to\infty\).

We will also use a Brownian motion up to an independent exponential time \(E\) of rate \(1/2\). If the endpoint is \(b\) and its local time is \(\ell\), the exponential-time field is described by the same two transformed generators: the branch from \(b\) away from zero is \(Z^{(0)}\) from \(\ell\); the other is \(Z^{(2)}\) from \(\ell\) for spatial length \(|b|\), followed by \(Z^{(0)}\). The initial two branches are conditionally independent. The joint mixing density is \(\frac12 e^{-|b|-\ell}\,db\,d\ell\).

To see this, for bounded continuous functions of finitely many local times write \(F_s=F((L_s(y_j))_j)\). The time-dependent occupation identity gives
\[
 \mathbb E_0[F_E\phi(B_E)]
 =\frac12\int_{\mathbb R}\phi(b)\int_0^\infty
   \mathbb E_0[e^{-\tau_b(\ell)/2} F_{\tau_b(\ell)}]\,d\ell\,db,
 \tag{2}
\]
where \(\tau_b(\ell)\) is the inverse of local time \(\ell\) at \(b\). Indeed apply the occupation identity to \(e^{-s/2}F_s\,ds\) by time discretization of this continuous factor on finite intervals, then substitute inverse local time in \(d_s L_s(b)\); bounded convergence extends the identity to the infinite interval. At the ordinary Brownian stopping time \(\tau_b(\ell)\), add the independent first-hit field to the inverse-local-time field of the Brownian motion started at \(b\). The latter has independent \(\operatorname{BESQ}(0)\) branches from \(\ell\), by the second Ray–Knight theorem. Squared Bessel additivity gives the unweighted pair of branches corresponding to the above description. The preceding \(h\)-transform then turns them into the claimed generators and contributes the weight \(e^{-|b|-\ell}\). This proves (2) in all finite-dimensional local-time distributions, and hence for the continuous field. These arguments use the occupation-density convention for which the two ordinary squared Bessel generators are \(2z\partial_z^2+d\partial_z\). The same computation with time-weight \(e^{-\lambda\tau_b(\ell)}\), taking \(h(z)=e^{-\sqrt{\lambda/2}\,z}\), yields
\[
 \mathbb E_0 e^{-\lambda\tau_b(\ell)}
   = e^{-(|b|+\ell)\sqrt{2\lambda}}\qquad(\lambda>0).
 \tag{3}
\]

The next three estimates control the competing peaks on the two sides of the crossing.

\subsection{Upper bounds on spatial maxima} For \(Z^{(2)}\) started from zero or from its stationary \(\mathrm{Exp}(1)\) law, the chance it reaches \(m\ge2\) in a spatial interval \([0,a]\) is at most \(C(a+1)m e^{-m}\). In fact \(Z^{(2)}\) is the squared norm of two independent Ornstein–Uhlenbeck coordinates \(dY_i=dW_i-Y_i\,ds\), so in these two cases \(\mathbb P(Z^{(2)}_s\ge m-1)\le e^{-(m-1)}\) at each \(s\). If begun at \(m\), the diffusion stays in \([m-1,m+1]\) for time \(c_0/m\) with probability at least \(1/2\), by stopping at exit, bounding drift over that time by \(3c_0\), and using Doob's inequality with quadratic variation bounded by \(6c_0\) for its martingale part. Take a small absolute \(c_0\). Thus each hit before \(a\) from below yields conditional expected occupation above \(m-1\), up to time \(a+1\), of at least \(c_0/(2m)\). The stationary chance of starting above threshold is itself \(e^{-m}\). This gives the asserted upper bound. For \(Z^{(0)}\) started at \(z<m\), the probability it ever reaches \(m\) is \((e^z-1)/(e^m-1)\), by the scale function and absorption at zero. Its extinction satisfies
\[
 \mathbb P_z(Z^{(0)}_s>0)=1-\exp\{-z/(e^{2s}-1)\}.
 \tag{4}
\]
This follows from the exponential-affine Laplace transform: \(u_s'=-2u_s(1+u_s)\) with \(u_0=\theta\), then let \(\theta\uparrow\infty\) in \(\mathbb E_z e^{-\theta Z^{(0)}_s}=e^{-z u_s}\). With initial law stochastically dominated by \(\mathrm{Exp}(1)\), integrating the scale formula plus the initial upper tail bounds the chance of reaching \(m\) by \(C(m+1)e^{-m}\). In the two profile descriptions above the initial values of these dimension-zero branches are so dominated: for the first-hit field the value at spatial length \(a\) has law \((1-e^{-2a})\mathrm{Exp}(1)\), and at an exponential time the dimension-two segment starts and ends under the stationary law. Consequently, writing \(M_a^{\mathrm{hit}}=\sup_y L_{\tau_a}(y)\) under drift \(+1\) and \(M_E=\sup_y L_E(y)\) under no drift,
\[
 \mathbb P_+(M_a^{\mathrm{hit}}\ge m)\le C(a+1)m e^{-m},
 \qquad \mathbb P_0(M_E\ge m)\le C(m+1)e^{-m}.
 \tag{5}
\]
For the second inequality use \(\mathbb E(|B_E|+1)<\infty\) in the endpoint mixture. For the first-hit field's restriction to \([a-g,a]\) with \(0<g\le a\), the upper bound is \(C(g+1)m e^{-m}\), from the initial spatial segment alone.

\subsection{Lower tails for the maximum before a drifted hit} For \(a\) large and \(m\ge3\),
\[
 \mathbb P_+(M_a^{\mathrm{hit}}\le m)
 \le C e^{-c a\,m e^{-m}}+C e^{-c a},
 \qquad
 \mathbb E_+[(1+M_a^{\mathrm{hit}})e^{-M_a^{\mathrm{hit}}}]\le C/a .
 \tag{6}
\]
It suffices to use \(Z^{(2)}\) over the spatial interval of length \(a\). Consider independent cycles between successive returns to level 1 after visiting level 2, after the initial hit of 1. Each cycle beginning at 1 has probability comparable to \(m e^{-m}\) of hitting \(m\) on its leg from 2 until return to 1, since the scale derivative is \(e^z/z\) and \(\int_1^m e^z/z\,dz\asymp e^m/m\) for \(m\ge3\). The cycle and initial time have exponential moments. For the upward legs this follows from uniform positive chance, from \(z\in[0,2]\), that the squared Gaussian Ornstein–Uhlenbeck vector after one unit exceeds 2. For the return from 2 to 1, take \(z^\eta\), \(0<\eta\le1/2\): \(\mathcal G_2 z^\eta=2\eta^2z^{\eta-1}-2\eta z^\eta\le-\eta z^\eta\) for \(z\ge1\); optional stopping gives the exponential moment at exponent \(\eta\). Thus at least \(\lfloor c_1 a\rfloor\) complete cycles fit with probability \(1-Ce^{-c_2 a}\) by the exponential Markov bound and a small \(c_1\). To bound the weak inequality \(\{M_a^{\mathrm{hit}}\le m\}\), count successful hits to \(m+1\), whose probability is still comparable to \(m e^{-m}\). Independence of completed-cycle clocks is not being asserted after conditioning on their lengths: use the unconditional chance that the first \(\lfloor c_1a\rfloor\) full cycles never succeed, plus the chance they have not all fit. This gives the first part of (6). For the second, integrate
\[
 \mathbb E[(1+M)e^{-M}]=\int_0^\infty m e^{-m}\mathbb P(M\le m)\,dm
\]
with \(M=M_a^{\mathrm{hit}}\). For \(m<3\) use the bound at 3; for \(m\ge3\), the substitution \(v=m e^{-m}\) has \(|v'|\ge (2/3)v\). The integral of \(e^{-cav}\,dv\) is \(O(1/a)\).

\subsection{A high peak to the right of the origin} We impose the conditions at an exponential time here. Section~\ref{lower} uses them at a deterministic remaining time \(r\), then integrates in \(r\) to recover the exponential law. For \(m\to\infty\) let \(g=2\log(m+2)\), and define \(D_m\) for the stopped Brownian path at \(E\) by
\[
 \sup_{1\le y\le2}L_E(y)\ge m,\qquad
 \sup_{y\le0}L_E(y)\le 2m/3,\qquad
 L_E(y)=0\ (y<-g),\qquad E\le m^2 .
\]
Then \(\mathbb P_0(D_m)\ge c\,m e^{-m}\) for all large \(m\).

To prove this last assertion, first fix \(y\in[1,2]\). By (3) at \(\lambda=1/2\), \(\mathbb P_0(L_E(y)\ge m)=e^{-y-m}\) (the equality-at-\(m\) event has probability zero). Conditional on survival to \(\tau_y(m)\), the profile then has the tilted Ray–Knight law described in the derivation of (2), with \(\ell=m,\ b=y\), and an independent ordinary Brownian path from \(y\) continues for a fresh exponential time. On the initial left branch of length \(y\), the value at 0 has mean \(m e^{-2y}+1-e^{-2y}\) and variance \(O(m+1)\) uniformly in \(1\le y\le2\), by the Ornstein–Uhlenbeck Gaussian representation. It is at most \(m/3\) with probability \(1-O(1/m)\). Beyond 0 the branch has dimension zero, and from any \(z\le m/3\) the probability it ever reaches \(m/2\) is \(O(e^{-m/6})\), while its probability of surviving in space to \(g\) is \(O(m e^{-2g})\) by (4). The fresh residual piece adds at most \(m/6\) to the entire profile with probability \(1-o(1)\) by (5) and translation invariance, and fails to hit \(-g\) with probability \(1-e^{-y-g}\) by the Brownian hitting-time Laplace transform. Finally the conditional mean of \(\tau_y(m)\) is \(y+m\) by differentiation in (3), and of the residual exponential time is 2, so the conditional probability of total duration exceeding \(m^2\) is \(O(1/m)\). The three constraints other than the high positive peak therefore hold with conditional probability \(1-o(1)\) uniformly in the chosen \(y\).

For the requisite factor \(m\), take Lebesgue measure of the set of high points \(y\in[1,2]\), assigning zero if any of the three other constraints fails. This nonnegative variable has expectation at least \(c e^{-m}\) by the conditional estimate. Its second moment is at most \(C e^{-m}/m\), as follows. For distinct \(y,z\in[1,2]\), conditional on hitting their two-point set before \(E\), their \emph{total} local time \(L_E(y)+L_E(z)\) is exponential of mean \(1+e^{-|y-z|}\). This is because the inverse of the total local time runs on the two-point set; at each inverse-local-time stopping level the remaining exponential killing time is fresh, and reflection exchanges the two states and leaves the total-local-time law unchanged. Hence the total surviving local time is memoryless. The stated mean from either state follows from \(\mathbb E_x L_E(v)=e^{-|x-v|}\) (Brownian rate-\(1/2\) resolvent). Thus, allowing failure to hit the set,
\[
 \mathbb P_0(L_E(y)\ge m,\ L_E(z)\ge m)
 \le \exp\{-2m/(1+e^{-|y-z|})\}
 \le e^{-m-cm|y-z|}.
\]
Integration over the unit square gives the second moment bound (the diagonal is null). Cauchy–Schwarz for the nonzero event now gives probability at least \(c m e^{-m}\). Every such outcome belongs to \(D_m\), as required.

\section{Stopping the change of drift at first passage}
\label{upper}

By Brownian scaling, for \(t=x^2\) the probability in (1) is the chance that the favourite location at time \(t\) of a standard Brownian motion is to the right of spatial level \(t\). Denote this favourite-location probability by \(\pi(t)\). On the event in question the path hits \(t\) by time \(t\). Set \(r=t-\tau_t\) on the hit event. Apply the drift \(+1\) change of measure \emph{only up to the hit}. The Radon–Nikodym weight for the original law up to the hit is \(e^{-t+\tau_t/2}=e^{-t/2}e^{-r/2}\). By strong Markov under the original law the continuation from spatial level \(t\), over remaining time \(r\), is an independent ordinary Brownian motion started at zero in translated coordinates. In particular, for a favourite location to the right of \(t\), the continuation must produce a local time at least the maximum already produced up to \(\tau_{t/2}\). Let \(M_{\mathrm{half}}\) be this earlier maximum under \(\mathbb P_+\).

Under \(\mathbb P_+\), \(\tau_a\) has the inverse Gaussian density
\[
 f_a(s)=\frac{a}{\sqrt{2\pi}s^{3/2}}\exp[-(a-s)^2/(2s)]\quad(s>0).
 \tag{7}
\]
For \(a\ge1\), \(\sup_{s>0} f_a(s)\le C/\sqrt a\), directly from this formula (on \([a/2,2a]\) use the prefactor; outside use the exponential). Conditional on the entire path through \(\tau_{t/2}\), the rest of the hitting time is independent with density \(f_{t/2}\). Consequently
\[
 \pi(t)
 \le e^{-t/2}\frac{C}{\sqrt t}\,
     \mathbb E_+\!\left[\int_0^\infty e^{-r/2}
           \mathbb P_0\!\left(\sup_y L_r(y)\ge M_{\mathrm{half}}\right)\,dr\right]
 \le C'e^{-t/2} t^{-3/2}
\]
by recognizing the time integral as twice the exponential-killing probability and then applying (5) and (6). This supplies the fixed-horizon upper bound at the original deterministic time.

\section{Lower bound by independent crossing blocks}
\label{lower}

Let \(m=\log t+\log\log t+C_*\) for a sufficiently large absolute constant \(C_*\), and \(g=2\log(m+2)\). Under drift \(+1\) call the past through \(\tau_t\) good if
\[
 \sup_y L_{\tau_t}(y)\le m-1,\qquad
 \sup_{t-g\le y\le t}L_{\tau_t}(y)\le m/6 .
 \tag{8}
\]
We first show that the subprobability law of \(\tau_t\) on this good past dominates \(c\,t^{-1/2}\,ds\) on \([t-m^2,t]\).

Put \(a=t/3\), and split the drifted path at successive first hits of \(a,2a,t\). The three crossing pieces are independent after translating their starting points, and each duration has density \(f_a\). For any event determined by at most two of these three pieces, the law of the sum of the three durations on that event is bounded above by \(C t^{-1/2}\) times the event probability times Lebesgue measure. Condition on the determining pieces and, if necessary, any other piece except one independent remaining duration, whose density has bound (7).

For the first failure in (8), if the last piece never touches \(a\), the full profile on \(y\le a\) equals the profile from the first two pieces there. The probability that the last piece touches \(a\) is at most \(e^{-2a}\), by the lower hitting probability for drift \(+1\) from \(2a\), ignoring its upper stopping location. On \(y>a\) only the last two pieces contribute, since the very first piece has not previously hit \(a\). Each two-piece maximum has the law of a translated (or unshifted) full maximum before a drifted hit of \(2a\). By (5) its probability of exceeding \(m-1\) is at most \(C t m e^{-m}\). Thus the subprobability density of the first failure is bounded by \(C t^{-1/2}(t m e^{-m}+e^{-2a})\), by the unused-piece argument. The second failure concerns a band entirely above \(a\) for large \(t\), and is determined only by the last two pieces. Its probability is \(O((g+1)m e^{-m/6})=o(1)\) by the final spatial band estimate after (5) with \(m/6\) in place of \(m\). The unused first piece smooths this failure in the same way. Since \(f_t(s)\ge c_3/\sqrt t\) uniformly for \(s\in[t-m^2,t]\) by (7), and \(t m e^{-m}\le C e^{-C_*}\), choose \(C_*\) large and then \(t\) large. Subtract the two bad subprobability measures from the total. This proves the required uniform lower density for (8).

After a good past, suppose the ordinary Brownian continuation over its remaining time \(r\) satisfies the three spatial conditions defining \(D_m\) in Section~\ref{profiles} (with \(r\) in place of \(E\)). Then a point at absolute location in \([t+1,t+2]\) has local time at least \(m\). Every point at or left of \(t\) has local time strictly less than \(m\): in \([t-g,t]\) its two contributions sum to at most \(m/6+2m/3=5m/6\), and below \(t-g\) the continuation contributes zero, so the first part of (8) applies. Thus any favourite location is to the right of \(t\). Integrate the stopped Girsanov formula over \(0\le r\le m^2\) using the uniform lower density of (8); the weight \(e^{-r/2}dr\) is twice the exponential law. This gives
\[
 \pi(t)\ge \frac{c\,e^{-t/2}}{\sqrt t}\ \mathbb P_0(D_m)
       \ge \frac{c'\,e^{-t/2}}{\sqrt t}\,m e^{-m}
       \ge c''\,e^{-t/2}t^{-3/2}.
\]
Together with Section~\ref{upper} and \(t=x^2\) this proves (1).

\section{Brownian estimates for a moving boundary}

Write \(M_s=\sup_y L_s(y)\). To prove Theorem~\ref{walk} we first strengthen the estimates from Sections~\ref{upper} and~\ref{lower}.

\subsection{A maximal upper bound} For \(T>0,\ x\) sufficiently large, and \(0\le e x/\sqrt T\le1\),
\[
 \mathbb P\{\exists s\le T,\ y\ge x\sqrt T:\ 0<L_s(y),\
                                  L_s(y)\ge M_s-e\}
 \le C x^{-3}e^{-x^2/2}.
 \tag{9}
\]
It is enough to use the same stopped proof as for the deterministic horizon: scale space by \(x/\sqrt T\), time by \(x^2/T\), and hence local time by \(x/\sqrt T\). In the scaled horizon \(t=x^2\), first hit \(t\) before the observation in (9), since the site \(y\ge t\) already has positive local time. The original Brownian continuation, up to the final horizon \(t\), must have produced a local time at least \(M_{\mathrm{half}}-1\); here \(M_{\mathrm{half}}\) is the maximum of the past up to the first hit of \(t/2\). This implication uses only monotonicity of local times in their time argument, so it holds for an observation at any time before the final horizon. Under the stopped drift-\(+1\) transform the weight is \(e^{-t/2}e^{-r/2}\) where \(r=t-\tau_t\). Conditional on the first half, the remaining crossing has a density bounded by \(C/\sqrt t\) by (7). Integrating the ordinary continuation over \(e^{-r/2}dr\) turns it into the independent rate-\(1/2\) exponential experiment. Estimate (5) bounds its maximum's upper tail at \((M_{\mathrm{half}}-1)_+\) by \(C(1+M_{\mathrm{half}})e^{-M_{\mathrm{half}}}\), and (6) bounds this expectation by \(C/t\). This gives (9). It also bounds the usual favourite maximum at a fixed \(T\), with \(e=0\).

\subsection{A high point with controlled endpoint} For \(a\) larger than an absolute constant, \(T>0\), put \(b=a+2/a\), \(y=b\sqrt T\). Define \(A(T,a)\) as the event that all three following conditions hold:
\[
 \begin{split}
 &\text{some }z\in[y+\sqrt T/b,\ y+2\sqrt T/b]\text{ has }
       L_T(z)\ge \sup_{v\le y}L_T(v)+\sqrt T/b,\\
 &B_T\in[y,y+3\sqrt T/b],\qquad
     \max_{s\le T}B_s\le 2y .
 \end{split}
 \tag{10}
\]
There are absolute constants bounding the probability of (10) below and above by positive multiples of
\[
 p(a)=a^{-3}e^{-a^2/2}.
 \tag{11}
\]
The upper bound follows from (9) at the level \(y\). For the lower bound scale with \(b/\sqrt T\) and \(t=b^2\). Apply the argument of Section~\ref{lower} at this horizon, with \(m=\log t+\log\log t+C_*\). The good past has maximum at most \(m-1\); on the last \(g=2\log(m+2)\) spatial units before the hit it is at most \(m/6\), with uniform subprobability hitting density at least \(c/\sqrt t\) for \(t-m^2\le\tau_t\le t\). The ordinary post-hit exponential experiment has some local time at \(u\in[1,2]\) at least \(m\), all left-side local times at most \(2m/3\), none below \(-g\), and duration at most \(m^2\). Add one condition to this experiment: its final position is in \([0,3]\). This keeps probability at least \(c m e^{-m}\) by the same second-moment proof: for each \(u\in[1,2]\), conditional on \(L_E(u)\ge m\), after the inverse local time \(m\) the fresh exponential residual Brownian motion from \(u\) ends in \([0,3]\) with a uniform positive probability (its translated density is \(\frac12e^{-|v-u|}\)). The other three conditional constraints fail with probability \(o(1)\) uniformly in \(u\), by the construction of \(D_m\) in Section~\ref{profiles}. Thus the expected Lebesgue measure of good high points is still bounded below by \(c e^{-m}\), and the unchanged two-point second moment is at most \(C e^{-m}/m\). Also require the post-hit running maximum to be at most \(t\) above its own starting point. Its failure probability is \(e^{-t}\) in the exponential experiment by the Brownian first-hit Laplace transform, negligible against \(m e^{-m}\). After the original first hit, the good past plus this experiment produce a local-time gap at least one over all points on or left of \(t\) (since \(5m/6\le m-1\) for large \(m\)). The endpoint and running maximum conditions in (10) hold after rescaling. Integrating with the same \(e^{-t/2}e^{-r/2}\) stopped-change weight against the lower hitting density proves
\( \mathbb P(A(T,a))\ge c b^{-3}e^{-b^2/2}\asymp p(a)\).

\section{Uniform transfer to the walk}
\label{transfer}

Use a coupling of the walk and Brownian motion with
\[
 \sup_{z\in\mathbb Z}|\xi(n,z)-L_n(z)|=o(n^{1/4+\epsilon})\quad\text{a.s.}
 \tag{12}
\]
for every \(\epsilon>0\), where \(\xi(n,z)\) is the walk's local time. This is the Révész strong approximation~\cite{Rev} as stated in \cite[\S3.5, (3.3)]{ST}, with a harmless possible difference of one visit at time zero. Fix \(0<\epsilon<1/8\). We also have almost surely
\[
 \sup_{v\in\mathbb R}|L_n(v)-L_n(\lfloor v\rfloor)|=O(n^{1/4+\epsilon}),
 \qquad \sup_v(L_{n+1}(v)-L_n(v))=O(\log(n+2)).
 \tag{13}
\]
We give details of both bounds. The distribution of the last supremum in (13) is that of \(M_1\), by independent increments and spatial translation; this variable has an exponential upper tail by (5) at the independent exponential time, since \(E\ge1\) with probability \(e^{-1/2}\). Brownian scaling gives \(M_n\le n^{1/2+\epsilon}\) eventually a.s., by the same tail and Borel–Cantelli. The Brownian range through time \(n\) is within \([-n,n]\) eventually by the reflection principle. On \([-n-1,n+1]\), for every adjacent dyadic pair \(u,v\) at distance \(2^{-j}\), Tanaka's formula expresses \(L_n(u)-L_n(v)\) as a term of modulus at most \(2\cdot2^{-j}\) and a continuous martingale with bracket at most \(4 M_n 2^{-j}\). The exponential martingale bound gives
\[
 \mathbb P\left(
   |\mathcal M_n|>n^{1/4+\epsilon}2^{-j/4},\
   \langle\mathcal M\rangle_n\le4 n^{1/2+\epsilon} 2^{-j}\right)
 \le 2\exp(-c n^\epsilon 2^{j/2}).
\]
The sum over \(O(n 2^j)\) pairs at each \(n,j\) is finite. Telescoping each \(v\) along its dyadic approximations from \(\lfloor v\rfloor\), then using continuity, proves the first bound of (13). Outside the expanded range both local times are zero. The estimates above give deterministic constants on an almost surely eventual event.

It follows that for all sufficiently large \(n\), every walk favourite \(z\) satisfies \(L_n(z)\ge M_n-C n^{1/4+\epsilon}\), by (12) and by taking an integer near a Brownian maximizer in (13). Also \(L_n(z)>0\) eventually: e.g. the Brownian range is at most \(2n^{1/2+\epsilon}\) eventually by the reflection principle, hence \(M_n\ge \frac12 n^{1/2-\epsilon}\) by occupation, which dominates the error. Conversely, suppose at some large real \(T\), \(n=\lfloor T\rfloor\), there is a Brownian \(z\) at least \(\sqrt T a_n+ c\sqrt T/a_n\) with
\[
 L_T(z)\ge \sup_{v\le \sqrt T a_n}L_T(v)+c\sqrt T/a_n
 \tag{14}
\]
for a fixed \(c>0\), and \(a_n=O(\sqrt{\log\log(n+3)})\). The integer \(\lfloor z\rfloor\) is above \(\sqrt n a_n\) for large \(n\). Its walk local time, by (12)–(13) and the time-\([n,T]\) increment bound, strictly exceeds every walk local time at an integer \(v\le \sqrt n a_n\), because the gap \(c\sqrt T/a_n\) dominates \(O(n^{1/4+\epsilon})\). Thus all walk favourites are above the required boundary at that \(n\).

\section{Convergence}
\label{conv}

The series \(I(a)\) is equivalent for finiteness to \(\int_0^\infty a_{\lfloor e^s\rfloor}^{-1}e^{-a_{\lfloor e^s\rfloor}^2/2}\,ds\), by the lengths \(\log(1+1/n)\asymp1/n\). Write \(J_k=\{s:k\le a_{\lfloor e^s\rfloor}^2<k+1\}\), an interval or empty set by monotonicity, and \(\ell_k=|J_k|\). When \(I(a)<\infty\), \(a_n\to\infty\); in particular for large \(n\) only large \(k\) matter. The equivalent series is \(\sum_k \ell_k k^{-1/2}e^{-k/2}\) after omitting small \(k\).

Partition each \(J_k\) into at most \(k\ell_k+1\) subintervals of length at most \(1/k\) (rounding by one is immaterial). A subinterval starting at \(\sigma\) has horizon \(T=e^{\sigma+1/k}\). A walk favourite at \(n\) with \(\log n\) in this subinterval and \(z\ge a_n\sqrt n\) lies above \(\sqrt{k}e^{\sigma/2}=x\sqrt T\) with \(x=\sqrt{k}e^{-1/(2k)}\). We may restrict to times \(a_n\le n^{1/8}\), since Hoeffding's maximal inequality and Borel–Cantelli rule out \( \max_{j\le n}S_j\ge n^{5/8}\) at all large \(n\). Ignore cells with no eligible integer \(n\). Otherwise \(x\le T^{1/8}\). The approximation in Section~\ref{transfer} and (9) with \(e=C T^{1/4+\epsilon}\) apply for all large \(T\), since \(ex/\sqrt T\le C T^{-1/8+\epsilon}\le1\). The resulting Brownian probability per cell is at most \(C k^{-3/2}e^{-k/2}\); the gap \(k-x^2\) is bounded. The sum of these probabilities is bounded by
\[
 C\sum_k(\ell_k k^{-1/2}+k^{-3/2})e^{-k/2}<\infty .
\]
Borel–Cantelli, (12)–(13), and the discarded large-threshold times prove the first claim.

\section{Divergence: logarithmic time mesh and two-time estimates}

It suffices to prove divergence with \(a_n\) larger than a fixed large \(A_0\) and \(a_n\le c_n=\sqrt{4\log\log(n+e^e)}\) eventually. In fact replace the sequence by \(\min(\max(a_n,A_0),c_n)\), which is nondecreasing and preserves divergence (if the lower truncation acts indefinitely the original sequence is bounded, and the truncated series still diverges). If the original threshold exceeds \(c_n\), an exceedance of the truncated threshold at such a time can occur only finitely often by the already proved convergence half at \(c_n\). At all other times the new threshold dominates the original one. Initial finite exceptions do not matter.

In each nonempty \(J_k\) discard its first \(D_k=10\log(k+2)\) units of logarithmic time (discard the whole interval if shorter), then take a mesh of spacing \(1/k\) inside the remainder. Endpoints can be excluded. Denote the resulting times \(s_i\) in increasing order, set \(T_i=e^{s_i}\), \(n_i=\lfloor T_i\rfloor\), \(\tilde a_i=a_{n_i}\), and let \(k_i\) be the corresponding \(k\). The capped growth implies distinct \(n_i\) eventually, since the observation time mesh within each group has ordinary spacings at least \(T_i/k_i\to\infty\); cross-group spacings are larger. The integral comparison in Section~\ref{conv} gives
\[
 \sum_i p(\tilde a_i)=\infty .
 \tag{15}
\]
Indeed each unit of logarithmic time in \(J_k\) contributes comparable to \(k^{-1/2}e^{-k/2}\), and has \(k\) samples per unit with weight comparable to \(k^{-3/2}e^{-k/2}\). Group truncations and mesh rounding lose in total at most \(C\sum_k(D_k+1/k) k^{-1/2}e^{-k/2}<\infty\). The same reasoning applies if some group has infinite length. For different groups \(i<j\) we have \(s_j-s_i\ge D_{k_j}\).

Consider \(A_i=A(T_i,\tilde a_i)\) of (10), and abbreviate \(b_i=\tilde a_i+2/\tilde a_i\), \(y_i=b_i\sqrt{T_i}\). The function \(a+2/a\) is increasing on this range, so \(b_j\ge b_i\) for \(i<j\).

\subsection{Nearby observation times} For fixed \(i\), consider \(j>i\) in the same group \(k\) with log separation \(s=s_j-s_i<D_k\). On \(A_i\), \(B_{T_i}\le (b_i+3/b_i)\sqrt{T_i}\); \(A_j\) requires \(B_{T_j}\ge b_j\sqrt{T_j}\). Conditional on \(\mathcal F_{T_i}\), independent Brownian increments therefore give the Gaussian tail at normalized threshold at least
\[
 \frac{\sqrt{k}(1-e^{-s/2})-3/\sqrt{k}}{\sqrt{1-e^{-s}}}.
\]
For \(s\le1\) and \(ks\) larger than an absolute constant this is at least \(c\sqrt{ks}\), using \(1-e^{-s/2}\ge c's\) and \(1-e^{-s}\le s\); for the remaining \(O(1)\) immediate neighbors use bound one. For \(1<s<D_k\) the threshold is at least \(c\sqrt k\) once \(A_0\) is large, and there are \(O(k\log(k+2))\) such neighbors. Summing \(e^{-c ks}\) along the mesh and \(O(k\log(k+2))e^{-ck}\) over the second range gives
\[
 \sum_{j\ \mathrm{near}\ i}\mathbb P(A_i\cap A_j)\le C\,\mathbb P(A_i).
 \tag{16}
\]

\subsection{Widely separated times} Every other \(i<j\) has \(s=s_j-s_i\ge D_{k_j}\), either by the within-group definition or by the discarded first group margin. On \(A_i\) the entire preceding Brownian maximum is at most \(2b_i\sqrt{T_i}\), hence
\[
 T_j^{-1/2}\max_{u\le T_i}B_u
 \le 2b_j e^{-s/2}\le C/b_j < b_j.
\]
The old path therefore supplies no local time to any point strictly above \(y_j\). If \(A_j\) then occurs, at least one full-path favourite lies strictly above \(y_j\), because the first condition in (10) strictly beats all left sites. Such a point remains a favourite of the future segment alone: all local-time scores only decrease when removing the old segment, and its score itself is unchanged. The normalized boundary for that independent future segment is
\[
 d_{ij}=\frac{y_j-B_{T_i}}{\sqrt{T_j-T_i}}\ge b_j-C/b_j .
\]
The ordinary fixed-time upper bound of Section~\ref{upper} for that future Brownian motion then gives
\[
 \mathbb P(A_i\cap A_j)\le C\,\mathbb P(A_i)\,p(\tilde a_j).
 \tag{17}
\]
Here \( (b_j-C/b_j)^{-3}\exp(-(b_j-C/b_j)^2/2)\le C' p(\tilde a_j)\) for sufficiently large \(A_0\). There is no assumption that the short log-time trials are independent.

\subsection{Infinitely many successes}
On any long finite range of indices, write \(H=\sum_i p(\tilde a_i)\) over the range. The mean of the count \(\sum_i\mathbf1_{A_i}\) is at least \(c H\) by (11), and its second moment is at most \(C(H+H^2)\) by (16), (17), and the corresponding single-event upper bound. Cauchy–Schwarz thus lower bounds the probability of at least one success by an absolute positive constant whenever \(H\ge1\). Taking arbitrary tails and then the limsup, (15) gives \(\mathbb P(A_i\text{ i.o.})\ge c_0>0\).

\subsection{Removing a fixed initial segment}
To obtain probability one for the robust witness property (14), fix any deterministic integer time \(s_0\) of the Brownian motion and condition on its entire past there. Apply the preceding second-moment proof to the independent future Brownian motion \(B_{s_0+\cdot}-B_{s_0}\), at the new deterministic horizons \(T_i'=T_i-s_0\) with the same \(\tilde a_i\) and group labels. Discard finitely many \(T_i\le2s_0\). The new logarithmic separations between two times are between the old separation and twice it (differentiate \(\log(e^s-s_0)\) for \(e^s>2s_0\)). Thus all far separations still meet the required bound, and the near sums in (16) remain bounded since their logarithmic spacings can only increase. Probabilities in (11) are uniform in the horizon. Consequently the future has successes infinitely often with conditional probability at least the same absolute \(c_0\). When added to any realized fixed prefix, these successes eventually give (14) with some absolute \(c>0\): the past's entire local time is bounded by \(M_{s_0}<\infty\); the starting-position offset \(B_{s_0}\) and horizon correction \(O(\tilde a_i s_0/\sqrt{T_i})\) are both \(o(\sqrt{T_i}/\tilde a_i)\). In particular
\[
 B_{s_0}+b_i\sqrt{T_i-s_0}
 \ge \tilde a_i\sqrt{T_i}+\sqrt{T_i}/\tilde a_i
\]
eventually, using \(b_i-\tilde a_i=2/\tilde a_i\). The future witness gap \(\sqrt{T_i-s_0}/b_i\) dominates the fixed prior maximum, so it gives (14) over all points to the left of \(\tilde a_i\sqrt{T_i}\). Let \(\mathcal E\) be the event that this robust witness (with, say, \(c=1/4\)) occurs at infinitely many of the deterministic horizons \(T_i\). It is measurable on the full Brownian path (the maxima of the continuous profiles can be tested on compact intervals and rational grids). We have \(\mathbb P(\mathcal E\mid\mathcal F_{s_0})\ge c_0\) for each integer \(s_0\). Martingale convergence to \(\mathbf1_{\mathcal E}\) then gives \(\mathbb P(\mathcal E)=1\).

Finally apply the converse transfer in Section~\ref{transfer} at each of these infinitely many \(T_i\), with \(n_i=\lfloor T_i\rfloor\) and \(\tilde a_i=a_{n_i}\) for the capped sequence. All walk favourites satisfy the strict inequality at the same infinitely many \(n_i\). The truncation at the start of this section restores the original sequence. This proves the divergent implication and completes the two-sided test.

%% file: references.tex
\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Lean's \texttt{iid\_favourite\_site\_test} proves Theorem~\ref{walk} with visits counted from time zero. The result \texttt{favourite\_location\_tail} gives Theorem~\ref{tail} assuming a continuous occupation density at time one and an almost-sure maximizer. The result \texttt{brownian\_time\_one} constructs the density at time one and a measurable leftmost maximizer, and proves the tail bounds for that choice. Lean also verifies the threshold $\gamma=1$ in the walk example for all tie choices. The intermediate estimates (9)--(17) are outside these claims. The formal proof starts with discrete walk estimates and transfers them to Brownian motion by finite grids and occupation comparisons. The proof here goes in the opposite direction and uses strong approximation of local times.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/S0009-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/s0009-shi-toth-favourite-sites/PROOF.md}{archived version}~\cite{Archive}
describe the original verification. The accompanying package contains 141 Lean source files, including two replay tools.

\kiwideclarations{Archive}{both theorems}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

%% file: main.bbl
\begin{references}
\bibitem{ER}
P.~Erdős and P.~Révész, On the favourite points of a random walk, \emph{Mathematical Structures -- Computational Mathematics -- Mathematical Modelling}, vol.~2, Sofia, 1984, 152--157.

\bibitem{BG}
R.~F. Bass and P.~S. Griffin, The most visited site of Brownian motion and simple random walk, \emph{Z. Wahrsch. Verw. Gebiete} \textbf{70} (1985), 417--436.

\bibitem{Rev}
P.~Révész, Local time and invariance, in \emph{Analytical Methods in Probability Theory}, Lecture Notes in Math. \textbf{861}, Springer, 1981, 128--145.

\bibitem{ST}
Z.~Shi and B.~Tóth, Favourite sites of simple random walk, \emph{Period. Math. Hungar.} \textbf{41} (2000), 237--249. \doiref{10.1023/A:1010389026544}. Numbering follows \arxivref{math/0006173}.

\bibitem{CS}
E.~Csáki and Z.~Shi, Large favourite sites of simple random walk and the Wiener process, \emph{Electron. J. Probab.} \textbf{3} (1998), paper 14, 1--31. \doiref{10.1214/EJP.v3-36}.

\bibitem{BM}
J.~Bertoin and L.~Marsalle, \href{https://www.numdam.org/item/SPS_1998__32__397_0/}{Point le plus visité par un mouvement brownien avec dérive}, \emph{Séminaire de Probabilités} \textbf{32} (1998), 397--411, Lecture Notes in Math. 1686.

\bibitem{Wang}
Z.~Wang, A sharp Brownian favourite-site tail and the upper functions of simple random walk, Zenodo (2026). \doiref{10.5281/zenodo.25777409}.

\bibitem{RY}
D.~Revuz and M.~Yor, \emph{Continuous Martingales and Brownian Motion}, 3rd ed., Grundlehren Math. Wiss. \textbf{293}, Springer, 1999.

\bibitem{First}
A.~V\'azquez Velasco, \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/3b68ec2891e550fe96606221249bb6ad745b3d1d/research/major-open-problems-2026-12-16/probability/shi-toth-favourite-sites-full-upper-function-test.md}{Integral test for favourite sites}, GitHub, 18 December 2026, revision \texttt{3b68ec2891}.

\bibitem{Tail} A.~V\'azquez Velasco, \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/3b68ec2891e550fe96606221249bb6ad745b3d1d/research/major-open-problems-2026-12-16/probability/shi-toth-brownian-favourite-location-sharp-tail.md}{Sharp tail of the Brownian favourite location}, GitHub, 18 December 2026, revision \texttt{3b68ec2891}.

\bibitem{Bor} A.~N.~Borodin, Distributions of functionals of Brownian local time. II, \emph{Theory Probab. Appl.} \textbf{34} (1989), 576--590. \doiref{10.1137/1134075}.

\bibitem{Bass} R.~F.~Bass, The rate of escape of the most visited site of Brownian motion, \emph{Electron. J. Probab.} \textbf{28} (2023), 1--12. \doiref{10.1214/23-EJP916}.

\bibitem{CRS} E.~Csáki, P.~Révész and Z.~Shi, Favourite sites, favourite values and jump sizes for random walk and Brownian motion, \emph{Bernoulli} \textbf{6} (2000), 951--975. \doiref{10.2307/3318465}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
